\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\Div}{\operatorname{Div}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\hW}{h_W}
\newcommand{\hh}{\hat h}

\begin{document}

\hypersetup{pdftitle={Reciprocal sums of elliptic divisibility sequences},pdfauthor={Shawn Krisman}}
\title[Reciprocal sums of elliptic divisibility sequences]{Elliptic zeta values: reciprocal sums of elliptic
divisibility sequences}

\author{Shawn Krisman}


\begin{abstract}
Let $W_n=\psi_n(P)$ be the elliptic divisibility sequence of an integral point $P$ of infinite order on an elliptic
curve over $\QQ$ given by an integral Weierstrass equation. We conjecture that $\sum_{n\ge1}W_n^{-s}$ is irrational for
every integer $s\ge1$. On the singular cubics the conjecture degenerates to known and open problems: on the cuspidal
cubic one has $W_n=n$ and the sums are $\zeta(s)$, and on the split nodal cubic $W_n$ is the Chebyshev sequence
$U_n(t)$, where the cases $s=1$, $s$ even and $s=3$ are known. On smooth curves nothing is known. We give numerical
evidence for seven curves. We then prove a series of partial results; they are short consequences of the
Liouville and Roth inequalities applied to the growth $\log|W_n|\sim h n^2$, which has no nodal counterpart. Sums
over divisibility chains are transcendental (whereas $\sum_k F_{2^k}^{-1}$ is a quadratic irrational); $1$,
$\sum_kW_{2^k}^{-s}$ and $\sum_kW_{3^k}^{-s}$ are linearly independent over $\QQ$; the sums over certain finite unions
of chains in the $3$-smooth numbers, and over "divisor towers" of counting function $\gg X/\log X$ infinitely often,
are irrational; by Eisenstein's theorem, the formal analogue over $\QQ(T)$ for a pencil of curves is
transcendental. We specialise Frobenius' elliptic Cauchy determinant to elliptic divisibility sequences. Finally we
prove that, under strong divisibility, the denominators of the partial sums lie between $e^{cN^3/\log N}$ and
$e^{CN^3}$, and that the size of a monomial in the $W_n$ is
fixed by its gauge weight, and we give a heuristic explanation, supported by an exact weight computation for the
Cauchy determinant, of why identities of this kind should not by themselves reach the full sum: being balanced,
they gain only quadratically in their length.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $E/\QQ$ be an elliptic curve given by a Weierstrass equation
\begin{equation}\label{eq:weier}
y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6,\qquad a_i\in\ZZ,
\end{equation}
and let $P\in E(\QQ)$ be a point of infinite order with integral coordinates. Let $\psi_n\in\ZZ[a_1,\dots,a_6,x,y]$
be the division polynomials of \eqref{eq:weier}, normalised by $\psi_1=1$ and $\psi_2=2y+a_1x+a_3$, with $\psi_3$,
$\psi_4$ and the recursion as in \cite[Exercise~3.7]{SilAEC}, and put
\[
W_n=\psi_n(P)\qquad(n\ge1).
\]
Then $W_n\in\ZZ$, $W_1=1$, $W_n\neq0$, $W_m\mid W_n$ whenever $m\mid n$, and
\begin{equation}\label{eq:eds}
W_{m+n}W_{m-n}=W_{m+1}W_{m-1}W_n^2-W_{n+1}W_{n-1}W_m^2\qquad(m>n\ge1).
\end{equation}
Sequences of this kind are the \emph{elliptic divisibility sequences} (EDS) of Ward \cite{Ward48}. They grow like
$\log|W_n|\sim\hW n^2$ with a constant $\hW>0$ (Lemma~\ref{lem:growth}), so for every integer $s\ge1$ the series
\[
\zeta_W(s)=\sum_{n\ge1}\frac1{W_n^{s}}
\]
converges very fast, and every term is rational.

\begin{conjecture}\label{conj:E}
Let $E/\QQ$ be an elliptic curve (so \eqref{eq:weier} is nonsingular), given by any integral Weierstrass equation
\eqref{eq:weier}, not necessarily minimal, and let $P\in E(\QQ)$ be a point of infinite order with integral
coordinates; bad reduction of $E$, and singular reduction of $P$ modulo some primes, are allowed. Then for every
integer $s\ge1$ the number $\zeta_W(s)$ is irrational.
\end{conjecture}

We expect more [heuristic]: $\zeta_W(s)$ should be transcendental, and $1,\zeta_W(1),\zeta_W(2),\dots$ should be
linearly independent over $\QQ$. We call the numbers $\zeta_W(s)$ \emph{elliptic zeta values}. The conjecture is meant
for every integral model: the class of sequences is closed under the \emph{gauge} $W_n\mapsto a^{n^2-1}W_n$ with
$a\in\ZZ\setminus\{0\}$, which corresponds to the change of model $(x,y)\mapsto(a^2x,a^3y)$ (Section~\ref{subsec:gauge}),
and gauged sums are different numbers. In particular the class does not depend on the sign convention: replacing
$\psi_2$ by $-(2y+a_1x+a_3)$, i.e.\ $\psi_n$ by $(-1)^{n^2-1}\psi_n$ (which is what one gets by dropping the sign in
\eqref{eq:ward} below), is the gauge $a=-1$. The values $\zeta_W(s)$ for odd $s$ do depend on the convention, since
the terms of even index change sign. Points with singular reduction are included; for them
the growth constant of $W_n$ exceeds the canonical height (Remark~\ref{rem:hW}).

\subsection*{The two degenerate strata}
The recurrence \eqref{eq:eds} makes sense for any integer sequence, and the sequences satisfying it degenerate in two
ways, along the singular cubics.
\begin{itemize}
\item \emph{Cusp.} The initial values $(W_2,W_3,W_4)=(2,3,4)$ give $W_n=n$, because
$(m+n)(m-n)=(m^2-1)n^2-(n^2-1)m^2$. Then $\zeta_W(s)=\zeta(s)$; it is irrational for even $s$ (Euler) and for $s=3$
(Ap\'ery \cite{Ape79}), and open for odd $s\ge5$.
\item \emph{Split node.} The initial values $(t,t^2-1,t^3-2t)$ with an integer $t\ge3$ give the Chebyshev sequence
$W_n=U_n(t)$, $U_0=0$, $U_1=1$, $U_{n+1}=tU_n-U_{n-1}$, because $U_{m+n}U_{m-n}=U_m^2-U_n^2$. For $t=3$ this is
$U_n(3)=F_{2n}$. Here $\zeta_W(1)\notin\QQ$ by Andr\'e-Jeannin's theorem \cite{AJ89}, which covers
$w_n=rw_{n-1}-sw_{n-2}$ with $s=\pm1$ (here $r=t$, $s=1$);
$\zeta_W(2s)$ is transcendental for every $s\ge1$ by
\cite{DNNS97}, who deduce from Nesterenko's theorem \cite{Nes96} that $\sum_nU_n^{-2s}$ is transcendental for
$U_n=(\alpha^n-\alpha^{-n})/(\alpha-\alpha^{-1})$ with $\alpha$ algebraic, $|\alpha|>1$ (here
$\alpha=(t+\sqrt{t^2-4})/2$);
and $\zeta_W(3)\notin\QQ$ for every integer $t\ge3$
\cite{KriL} (for $t=3$, \cite{Kri26}). At the rational points $t=b+b^{-1}$, outside the integral setting, the cube sum
is also irrational \cite{KriB}. Odd $s\ge5$ are open.
\end{itemize}
The nodal stratum is exactly the norm-one case: for a Lucas sequence $U_n(P,Q)$ one computes
$U_4U_2^3-U_3^3=Q\,U_5$, so \eqref{eq:eds} at $(m,n)=(3,2)$ holds only for $Q=1$. In particular the Fibonacci numbers,
the Pell numbers ($Q=-1$) and the Mersenne numbers $2^n-1$ ($Q=2$) are \emph{not} elliptic divisibility sequences,
although they are divisibility sequences. So Conjecture~\ref{conj:E} contains, on its boundary, Ap\'ery's theorem and
the irrationality of $\zeta(5)$, and the cube sums of norm-one Lucas sequences. On smooth curves nothing is known; we
found no result on reciprocal sums of elliptic divisibility sequences in the literature (see the remarks at the end of
this introduction).

\subsection*{Quadratic growth}
The partial results below exploit one feature that separates the smooth case from the nodal one: the height of $W_n$
grows quadratically in $n$, while that of $U_n(t)$ grows linearly. The Millin series
\[
\sum_{k\ge0}\frac1{F_{2^k}}=\frac{7-\sqrt5}2
\]
\cite{Mil74} shows that sums over the chain $\{2^k\}$ can be algebraic in the nodal stratum; and indeed for Fibonacci
numbers lacunary sums $\sum1/F_{n_k}$ are transcendental once $n_{k+1}/n_k\ge c>2$, with no divisibility condition.
The value $c=2$ is excluded by the Millin series. Nguyen \cite{Ngu20} proves this with the Subspace Theorem. For an EDS the analogous sums are always transcendental (Theorem~\ref{thm:chain}). The same mechanism
gives a short list of irrationality results, which we prove in Section~\ref{sec:chains}:
\begin{enumerate}
\item for every divisibility chain $n_1\mid n_2\mid\cdots$ and bounded nonzero integers $\varepsilon_k$, the number
$\sum_k\varepsilon_kW_{n_k}^{-s}$ is transcendental, and it has irrationality exponent at least $4$
(Theorem~\ref{thm:chain}); without divisibility, ratio $\liminf n_{k+1}/n_k>\sqrt2$ gives irrationality and
$>\sqrt3$ transcendence (Theorem~\ref{thm:ratio});
\item $1$, $\sum_kW_{2^k}^{-s}$, $\sum_kW_{3^k}^{-s}$ are linearly independent over $\QQ$; more generally for any two
multiplicatively independent bases (Theorem~\ref{thm:twochains});
\item the sums over $\{2^a\}\cup\{3\cdot2^a\}$ and over $\{2^j3^a:0\le j\le3\}$ are irrational
(Theorem~\ref{thm:unions});
\item for every divisor tower $M_1\mid M_2\mid\cdots$ in which each new prime factor exceeds the previous term, the sum
over $\bigcup_K\Div(M_K)$ is irrational; such index sets have density zero, but can have counting function
$\gg X/\log X$ infinitely often (Theorem~\ref{thm:tower}, Proposition~\ref{prop:towerdensity}).
\end{enumerate}
In Section~\ref{sec:pencil} we prove a function-field analogue: for the pencil $y^2+y=x^3+Tx$ with $P=(0,0)$, the formal
series $\sum_n W_n(T)^{-s}\in\QQ((T^{-1}))$ is transcendental over $\QQ(T)$ (Theorem~\ref{thm:pencil}), by Eisenstein's
theorem.

These proofs are short. Every theorem of Section~\ref{sec:chains} follows from Lemma~\ref{lem:criterion} or the same
argument with two sums, that is, from Liouville's inequality or Roth's theorem combined with
$|W_n|=e^{\hW n^2+o(n)}$; the variants differ only in how a
common denominator of the partial sums is bounded. Theorem~\ref{thm:pencil} is Eisenstein's theorem applied to one
leading-coefficient computation, and Theorem~\ref{thm:cauchy} below is a direct specialisation of Frobenius' identity.
What is new here is mainly the conjecture itself, its relation to the degenerate strata, the numerical evidence, and
the description of two obstructions to a proof; the full sums $\zeta_W(s)$ remain out of reach of all the methods
of this paper.

\subsection*{The elliptic Cauchy determinant and the obstruction}
The irrationality proofs in both degenerate strata build rational approximations with an explicit product
structure (Ap\'ery's binomial sums; the Hankel determinants of \cite{Kri26,KriL,KriB}). For an EDS the natural
identity is Frobenius' elliptic Cauchy determinant \cite{Fro82}. In Section~\ref{sec:cauchy} we specialise it
(Theorem~\ref{thm:cauchy}): for $K,k\ge1$, $m\ge0$ and $N=K(K-1)+K(m+k)-k$,
\[
\det_{0\le i,j<K}\Bigl(\frac{W_{i+j+m}}{W_{i+j+m+k}}\Bigr)=(-1)^{K+1}\,
\frac{W_k^{K-1}\,W_N\prod_{i<j}W_{j-i}^2}{\prod_{i,j}W_{i+j+m+k}} .
\]
In Section~\ref{sec:obstructions} we discuss why this identity does not lead to a proof of Conjecture~\ref{conj:E}.
We separate what is proved from what is heuristic.
\begin{itemize}
\item \emph{Proved (N1, Proposition~\ref{prop:N1}).} The partial sums have huge denominators: for strongly divisible
$W$, $\log\den\sum_{n\le N}W_n^{-1}\ge(\tfrac7{24}+o(1))\hW N^3/\log N$, and the natural upper bound is
$\hW N^3/(3\zeta(3))$, while the tail is only $e^{-\hW N^2}$. So truncations of the series cannot be fed into
Liouville's inequality.
\item \emph{Proved (N2, Proposition~\ref{prop:weight} and \eqref{eq:cancel}).} The size of a monomial in the $W_n$ is
determined by its gauge weight up to logarithmic terms. For the Cauchy determinant an exact weight count shows that
the terms of order $K^4$ and $K^3$ cancel, so that for fixed $m,k$ the determinant has size $e^{O(K^2(\log K)^C)}$.
\item \emph{Heuristic (Remark~\ref{rem:N2}).} Approximation schemes built only from gauge-homogeneous identities, such
as the Cauchy determinant, should gain only an amount quadratic in their length, whereas any proof of
Conjecture~\ref{conj:E} seems to need a cubic gain. We do not prove either half of this statement.
\end{itemize}
The sum over the $3$-smooth numbers is an intermediate case, for which the partial-sum method provably fails
(Proposition~\ref{prop:smooth}).

\subsection*{Status of the results}
This paper was written with the help of Claude (Anthropic), an AI system, and has had internal checks and an internal referee report only; it has not been refereed externally. The theorems of
Sections~\ref{sec:chains}--\ref{sec:cauchy} and the propositions of Section~\ref{sec:obstructions} are proved here,
given the literature inputs stated as lemmas in Section~\ref{sec:eds} (the growth of $W_n$, which rests on Siegel's
theorem and on David's lower bounds for linear forms in elliptic logarithms \cite{Dav95}, and Ward's
$\sigma$-function representation). The statements of Section~\ref{sec:obstructions} labelled ``heuristic'' are not
theorems. All numerical claims were obtained with exact rational arithmetic, except
where we say otherwise. The scripts are distributed with the paper as ancillary files (directory \texttt{anc/}).

\subsection*{Related work}
Elliptic divisibility sequences were introduced by Ward \cite{Ward48}; see \cite{EPSW03} for a survey and
\cite{Shi00,Swa03,Sil88,EMW06,SS06} for their arithmetic. Silverman and Stephens \cite{SS06} show that the signs of an
EDS are governed by an irrational rotation, which reflects the analytic form we use below. Hone \cite{Hon15}
considers series built from doubly exponential nonlinear recurrences, whose values are transcendental by their growth;
the growth $e^{hn^2}$ of an EDS is of a different kind. We found no previous work on the irrationality of
$\zeta_W(s)$.

\section{Elliptic divisibility sequences}\label{sec:eds}

We collect the facts used later. Throughout, $E$, $P$ and $W_n=\psi_n(P)$ are as in the introduction; we extend $W$ to
$\ZZ$ by $W_0=0$ and $W_{-n}=-W_n$.

\subsection{Algebra}
Ward \cite{Ward48} defined an elliptic divisibility sequence as an integer sequence with $W_0=0$, $W_1=1$, $W_2\mid W_4$
satisfying \eqref{eq:eds}, showed that such sequences are divisibility sequences, and parametrised the nonsingular
ones by elliptic functions. The division polynomials give the standard examples: since $\psi_{mn}/\psi_m$ is a
polynomial with integer coefficients in $a_1,\dots,a_6,x,y$, an integral point gives an integral divisibility sequence.
Every EDS satisfies the three-index relation
\begin{equation}\label{eq:eds3}
W_{m+n}W_{m-n}W_r^2=W_{m+r}W_{m-r}W_n^2-W_{n+r}W_{n-r}W_m^2\qquad(m,n,r\in\ZZ),
\end{equation}
of which \eqref{eq:eds} is the case $r=1$; see \cite{Ward48,Swa03}. Analytically, \eqref{eq:eds3} is the Riemann
relation for the $\sigma$-function (Section~\ref{subsec:analytic}).

\subsection{Gauge}\label{subsec:gauge}
Give $a_i$ weight $i$, $x$ weight $2$ and $y$ weight $3$. Then $\psi_n$ is homogeneous of weight $n^2-1$. Hence for
$a\in\ZZ\setminus\{0\}$ the model with coefficients $a^ia_i$ and the integral point $(a^2x(P),a^3y(P))$ give the
sequence $a^{n^2-1}W_n$. Conversely \eqref{eq:eds} and \eqref{eq:eds3} are invariant under $W_n\mapsto a^{n^2-1}W_n$,
because both sides are homogeneous for this weight. We call $\wt\bigl(\prod_iW_{n_i}^{e_i}\bigr)=\sum_ie_i(n_i^2-1)$
the \emph{gauge weight} of a Laurent monomial in the $W_n$.

In the cuspidal stratum the gauged sums $\sum_n1/(n\,a^{n^2-1})$, $|a|\ge2$, are irrational by an elementary tail
argument. The partial sum up to $N$ has a denominator dividing $\lcm(1,\dots,N)\,|a|^{N^2-1}$, and
$\log\lcm(1,\dots,N)=(1+o(1))N$ by the prime number theorem. The tail $t_N$ satisfies
$t_N=\pm|a|^{-((N+1)^2-1)}(N+1)^{-1}(1+O(|a|^{-2N}))$, so it is nonzero and
\[
\lcm(1,\dots,N)\,|a|^{N^2-1}|t_N|\le e^{(1+o(1))N}|a|^{-2N}=e^{-(2\log|a|-1+o(1))N}\to0,
\]
because $2\log|a|\ge2\log2>1$. If the sum were $p/q$, then the numbers
$q\lcm(1,\dots,N)|a|^{N^2-1}t_N$ would be nonzero integers tending to $0$. For smooth curves gauging does not help in this way, because the denominators of
the partial sums grow like $e^{cN^3}$ already for $a=1$ (Section~\ref{subsec:N1}).

\subsection{Analytic form}\label{subsec:analytic}
Let $L\subset\CC$ be the period lattice of \eqref{eq:weier} (the lattice attached to the short Weierstrass form of
$c_4,c_6$ with the same $u=1$ normalisation), $\sigma$ its Weierstrass $\sigma$-function, and $z\in\CC$ an elliptic
logarithm of $P$. The classical formula for the division polynomials is
\begin{equation}\label{eq:ward}
W_n=(-1)^{n^2-1}\,\frac{\sigma(nz)}{\sigma(z)^{n^2}}\qquad(n\in\ZZ);
\end{equation}
the sign is fixed by comparing $\psi_2=2y+a_1x+a_3=\wp'(z)=-\sigma(2z)/\sigma(z)^4$ and the leading terms at $z\to0$,
and it is itself a gauge (with $a=-1$). Ward \cite{Ward48} proved that every nondegenerate EDS over $\CC$ has this form
up to a gauge $\lambda^{n^2-1}$ with $\lambda\in\CC^\times$. See also \cite{Swa03,Hon05,EPSW03}.

Let $\eta:\CC\to\CC$ be the $\RR$-linear map with $\eta(\omega)$ the quasi-period of $\omega\in L$, so that
$\sigma(u+\omega)=\pm e^{\eta(\omega)(u+\omega/2)}\sigma(u)$, and put
\[
\Lambda(u)=\log\bigl|e^{-\frac12u\eta(u)}\sigma(u)\bigr|\qquad(u\in\CC\setminus L).
\]
Then $\Lambda$ is $L$-periodic, real-analytic off $L$, and $\Lambda(u)=\log|u-\omega|+O(1)$ near each $\omega\in L$; up
to sign and an additive constant it is the archimedean N\'eron local height \cite[Ch.~VI]{SilAT}. Since $\eta$ is
$\RR$-linear, $nz\,\eta(nz)=n^2\,z\,\eta(z)$, and \eqref{eq:ward} gives the exact formula
\begin{equation}\label{eq:logW}
\log|W_n|=\hW\,(n^2-1)+\Lambda(nz)-\Lambda(z),\qquad \hW:=-\Lambda(z).
\end{equation}
The Gaussian factors cancel: this is the analytic form of gauge invariance. Writing $e^{\Lambda}$ with Jacobi's
$\vartheta_1$ (and a Gaussian factor in $\operatorname{Im}(u/\omega_1)$) gives the theta form
$1/|W_n|=c\,e^{-\hW n^2}/|\vartheta(nz)|$ with an $L$-periodic modulus $|\vartheta|=e^{\Lambda}$. If $P$ lies on the
identity component of $E(\RR)$ one can take $z$ real, and $1/W_n$ is a Gaussian weight times the reciprocal of a theta
function along the irrational rotation $n\mapsto nz/\omega_1\bmod1$. If $P$ lies on the other component, $nz$ is real
modulo $L$ for even $n$ and lies on the shifted line $\RR+\omega_2/2$ for odd $n$; then $\Lambda(nz)$ is bounded for odd
$n$ and only the even terms see the logarithmic singularity. (For $37a$, $P=(0,0)$, this matches the observation that
the odd terms are $e^{-\hW n^2}$ times a real-analytic function of $nz$.)

\subsection{Growth}
The only arithmetic input into Sections~\ref{sec:chains} and \ref{sec:obstructions} is the following lemma.

\begin{lemma}\label{lem:growth}
There are constants $C>0$, $\hW>0$ and a function $E(n)=O((\log 2n)^{C})$ such that for $n\ge1$
\begin{equation}\label{eq:growth}
\hW(n^2-1)-E(n)\ \le\ \log|W_n|\ \le\ \hW(n^2-1)+C .
\end{equation}
Moreover $\hW\ge\hh(P)$, where $\hh$ is the canonical height normalised so that $\log B_n\sim\hh(P)n^2$ for the
denominators $x(nP)=A_n/B_n^2$.
\end{lemma}

\begin{proof}[Proof and references]
The upper bound follows from \eqref{eq:logW}, since $\Lambda$ is bounded above. For the lower bound, let
$\omega_n\in L$ be the lattice point nearest to $nz$; then $\Lambda(nz)\ge\log|nz-\omega_n|-C$, and $nz\ne\omega_n$
because $P$ has infinite order. David's lower bound for linear forms in elliptic logarithms \cite{Dav95} gives
$\log|nz-\omega_n|\ge-E(n)$ with $E(n)=O((\log n)^{C})$. Precisely, write $\omega_n=m_1\omega_1+m_2\omega_2$ in a
basis of $L$ with $\omega_2/\omega_1$ in the standard fundamental domain, so $|m_i|\ll n$, and apply
\cite[Th\'eor\`eme~2.1]{Dav95} over $K=\QQ$ with $k=3$ to the nonzero linear form $nu_1-m_1u_2-m_2u_3$ at
$(u_1,u_2,u_3)=(z,\omega_1,\omega_2)$, taking $\mathcal E_1=\mathcal E_2=\mathcal E_3$ to be the curve
$y^2=4x^3-g_2x-g_3$ with $g_2=c_4/12$, $g_3=c_6/216\in\QQ$, whose $\wp$-function has lattice $L$. The theorem
allows any complex $u_i$ with $(\wp(u_i),\wp'(u_i))$ rational, or $u_i$ a pole of $\wp$, so periods are allowed and
$z$ need not be real: $P$ may lie on either component of $E(\RR)$. Theorem~2.1 of \cite{Dav95} says that if
$\log|\mathcal L(v)|$ is below an explicit bound of the form $-c\,(\log B)(\log\log B)^{k+1}$, where $B$ bounds the
coefficients and $c$ depends on the curves and the $u_i$, then $\mathcal L(v)=0$. Since $nz\ne\omega_n$ and $B\ll n$,
it gives $\log|nz-\omega_n|\ge-C'(\log n)(\log\log n)^{4}$ for $n\ge3$, with $C'$ depending only on $E$ and $z$; cf.\
the use of \cite{Dav95} for $\log B_n$ in \cite[(7)]{EMW06}.
For the last statement: $x(nP)=\phi_n(P)/\psi_n(P)^2$ with $\phi_n=x\psi_n^2-\psi_{n+1}\psi_{n-1}$ integral, so
$B_n\mid W_n$; and $\log B_n=\hh(P)n^2-\frac12\log^+|x(nP)|+O(1)=\hh(P)n^2+O(E(n))$, since $|x(nP)|$ is large only when
$nz$ is close to $L$. Positivity of $\hh(P)$ is the nondegeneracy of the canonical height on points of infinite order.
\end{proof}

\begin{remark}\label{rem:growthweak}
All our irrationality proofs use only $E(n)=o(n)$, through Lemma~\ref{lem:tail}, which sums over all $n>n_0$.
For index sets $A=\{n_1<n_2<\cdots\}$ with $n_{j+1}\ge rn_j$ for some $r>1$ and all large $j$, the weaker bound
$E(n)=o(n^2)$ suffices for the following variant: for bounded nonzero integers $\varepsilon_n$ and $n_j\in A$,
\[
\sum_{i\ge j}\varepsilon_{n_i}W_{n_i}^{-s}=\varepsilon_{n_j}W_{n_j}^{-s}\bigl(1+O(e^{-c\,n_j^2})\bigr),\qquad
\Bigl|\sum_{i\ge j}\varepsilon_{n_i}W_{n_i}^{-s}\Bigr|\le e^{-s\hW n_j^2+o(n_j^2)},
\]
with $c>0$ depending on $r$, $\hW$ and $s$. Indeed, by \eqref{eq:growth} with $E(n)=o(n^2)$, the term of index
$n_{j+i}\ge r^in_j$ is at most $e^{-s\hW r^{2i}n_j^2(1-o(1))}$, while the first term is at least
$e^{-s\hW n_j^2-sC}$. The proofs of Theorems~\ref{thm:chain}, \ref{thm:ratio}, \ref{thm:twochains} and
\ref{thm:unions} use Lemma~\ref{lem:tail} only through these two properties, with margins that are a constant
multiple of $n_j^2$, and their index sets satisfy the ratio condition: with $r=2$ for chains, any
$r\in(\sqrt2,\liminf n_{k+1}/n_k)$ in Theorem~\ref{thm:ratio}, $r=a$ and $r=b$ for the two chains, and $r=4/3$,
resp.\ $r=9/8$, for the two sets of Theorem~\ref{thm:unions}. So these four theorems need only $E(n)=o(n^2)$. The
asymptotic $\log|W_n|\sim\hW n^2$, i.e.\ $E(n)=o(n^2)$, follows from Siegel's theorem in the form
$\log|x(nP)|=o(n^2)$ (cf.\ \cite[Ch.~IX]{SilAEC}) and needs no effective input. Theorem~\ref{thm:tower} needs
$E(n)=o(n)$.
\end{remark}

\begin{remark}\label{rem:hW}
If $W_n=\pm B_n$, which happens for instance when $P$ reduces to a nonsingular point modulo every prime
(for integral $P$ on an integral, not necessarily minimal, model, Ayad's theorem \cite[Th\'eor\`eme~A]{Ay92} then
gives $\gcd(\phi_n(P),\psi_n(P))=1$ for all $n$),
then $\hW=\hh(P)$. In general $W_n/B_n$ can grow like $e^{cn^2}$ through primes at which $P$ has singular reduction:
for $y^2=x^3+17$, $P=(-2,3)$ (singular reduction at $2$ and $3$) we find $\log|W_{400}|/400^2=0.7330$, while
$\hh(P)=0.2273$. In our other six examples (Table~\ref{tab:curves}) $P$ reduces to a nonsingular point modulo every
prime: this only needs checking at the primes dividing the discriminant of the model, namely $37$ for $37a$, $43$ for $43a$, $389$ for
$389a$, $2$ and $3$ for $y^2=x^3-2$, $2$ and $5$ for $y^2=x^3-25x$, and $2$ for $y^2=x^3-2x$ (\texttt{anc/check\_ayad.py}).
So $\hW=\hh(P)$ exactly for these six pairs, by Ayad's theorem; the small differences in Table~\ref{tab:curves} come from the
error terms in \eqref{eq:growth}, divided by $n^2=400^2$.
\end{remark}

\subsection{Strong divisibility, primitive parts and least common multiples}\label{subsec:SD}
We say that $W$ is \emph{strongly divisible} if
\begin{equation}\tag{SD}
\gcd(W_m,W_n)=|W_{\gcd(m,n)}|\qquad(m,n\ge1).
\end{equation}
The denominator sequence $(B_n)$ always has this property (it reflects the filtration of $E(\QQ_p)$ by the formal
group; see \cite{EPSW03,Sil88}), so (SD) holds whenever $W_n=\pm B_n$. It can fail for $\psi_n(P)$ at primes of bad
reduction: for $y^2=x^3+17$, $P=(-2,3)$ already $\gcd(W_2,W_3)=6$. In particular (SD) holds for the six pairs of
Remark~\ref{rem:hW}, where $W_n=\pm B_n$. Silverman \cite{Sil88} showed that all but finitely many terms of an EDS have a primitive
prime divisor, and there are uniform results \cite{EMW06}; we shall not need them.

\begin{lemma}\label{lem:lcm}
Let $a_1,a_2,\dots$ be nonzero integers such that $\gcd(a_m,a_n)=|a_{\gcd(m,n)}|$ for all $m,n\ge1$. Then
$\Phi_n=\prod_{d\mid n}a_d^{\mu(n/d)}$ is an integer for every $n$, and
$\lcm\{a_n:n\in D\}=\prod_{n\in D}|\Phi_n|$ for every finite set $D\subset\NN$ closed under taking divisors; in
particular $\lcm(a_1,\dots,a_N)=\prod_{n\le N}|\Phi_n|$.
\end{lemma}

\begin{proof}
Fix a prime $p$ and let $S_k=\{n:\ p^k\mid a_n\}$ for $k\ge1$. If $m,n\in S_k$ then $\gcd(m,n)\in S_k$, and $S_k$ is
closed under taking multiples (put $m\mid n$ in the hypothesis). Hence $S_k$ is empty or the set of multiples of its
least element $r_k$; and $r_k\mid r_{k+1}$ since $S_{k+1}\subset S_k$. So $\ord_p a_n=\#\{k:\ r_k\mid n\}$, and Möbius
inversion gives $\ord_p\Phi_n=\#\{k:\ r_k=n\}\ge0$. Finally, since $D$ is divisor-closed and the $r_k$ form a divisor chain,
$\ord_p\lcm\{a_n:n\in D\}=\max_{n\in D}\#\{k: r_k\mid n\}=\#\{k:\ r_k\in D\}=\sum_{n\in D}\ord_p\Phi_n$, the maximum
being attained at the largest $r_k$ lying in $D$.
\end{proof}

\section{Numerical evidence}\label{sec:numerics}

We computed $\zeta_W(s)$ for $s=1,2,3$ and the seven pairs $(E,P)$ of Table~\ref{tab:curves}. The scripts are
\texttt{anc/hunt.py} and \texttt{anc/eds.py}; the output is \texttt{anc/hunt\_out.txt}.

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lllll@{}}
\toprule
curve & $P$ & $W_2,W_3,W_4,W_5$ & $\log|W_{400}|/400^2$ & $\hh(P)$\\
\midrule
$37a$ & $(0,0)$ & $1,-1,1,2$ & $0.025553$ & $0.025556$\\
$43a$ & $(0,0)$ & $1,1,-1,-2$ & $0.031395$ & $0.031408$\\
$389a$ & $(-1,1)$ & $3,-19,-129,3376$ & $0.343303$ & $0.343334$\\
$y^2=x^3-2$ & $(3,5)$ & $10,171,-7660,\dots$ & $0.674785$ & $0.674788$\\
$y^2=x^3+17$ & $(-2,3)$ & $6,-360,-59616,\dots$ & $0.733002$ & $0.227308$\\
$y^2=x^3-25x$ & $(-4,6)$ & $12,-2257,-1494696,\dots$ & $0.949727$ & $0.949741$\\
$y^2=x^3-2x$ & $(-1,1)$ & $2,-13,-84,1525$ & $0.304352$ & $0.304355$\\
\bottomrule
\end{tabular}
\caption{The seven test pairs; $37a$, $43a$, $389a$ are $y^2+y=x^3-x$, $y^2+y=x^3+x^2$ and $y^2+y=x^3+x^2-2x$. $\hh(P)$ is one half of the value of PARI/GP's \texttt{ellheight}; the column
$\log|W_{n}|/n^2$ differs from $\hW$ by $O(n^{-2}E(n))$, by \eqref{eq:growth}. For $y^2=x^3+17$ see
Remark~\ref{rem:hW}.}\label{tab:curves}
\end{table}

\subsection*{Method}
For each $(E,P,s)$ the partial sum $S=\sum_{n\le N}W_n^{-s}$ was computed as an exact rational number, with $N$ the
least index such that $|W_{N+1}|^s>10^{2000}$, capped at $N=399$. We take the interval $[S-\delta,S+\delta]$ with
$\delta=2|W_{N+1}|^{-s}$. That it contains $\zeta_W(s)$ is not certified: the bound $|\zeta_W(s)-S|\le\delta$ rests on
the very fast growth of $|W_n|$ beyond $N$, which we observed but did not prove with an explicit form of
Lemma~\ref{lem:growth} (the margin is large: $|W_{N+1}|^s>10^{1770}$ in every case, while the denominators excluded below are below
$10^{223}$). We then computed the continued fraction expansion common to both endpoints of the interval. In every case the first $400$ partial quotients agree; so the value
is not a rational number whose denominator is smaller than the denominator $q$ of the convergent
$[a_0;a_1,\dots,a_{398}]$ (the set of real numbers with a given continued fraction prefix is an interval, and a rational
number in it has denominator at least $q$). The exponents $\lfloor\log_{10}q\rfloor$ range from $194$ to $222$:

\begin{center}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
$s$ & $37a$ & $43a$ & $389a$ & $x^3-2$ & $x^3+17$ & $x^3-25x$ & $x^3-2x$\\
\midrule
$1$ & $206$ & $204$ & $215$ & $203$ & $207$ & $203$ & $207$\\
$2$ & $210$ & $220$ & $200$ & $204$ & $221$ & $194$ & $202$\\
$3$ & $201$ & $213$ & $215$ & $211$ & $222$ & $211$ & $216$\\
\bottomrule
\end{tabular}
\end{center}

\noindent (Each entry $e$ means: no rational number with denominator $<10^{e}$ lies in $[S-\delta,S+\delta]$; so
$\zeta_W(s)$ is not such a rational, provided the uncertified tail bound holds.) The
partial quotients look unremarkable. For the $21$ pairs $(E,P,s)$ the largest of the first $400$ partial quotients lies
between $228$ and $8619$, with two isolated exceptions: $137548$ for $43a$, $s=2$, and $42750$ for $y^2=x^3-25x$, $s=3$. For $37a$,
\begin{align*}
\zeta_W(1)&=0.85687957846002277775138881347\dots,\\
\zeta_W(2)&=5.48769340936259124331521269372\dots,\\
\zeta_W(3)&=1.06721388892878165257216987680\dots.
\end{align*}
(Since $W_1=W_2=1$, $W_3=-1$ and $W_4=1$ here, $\zeta_W(2)$ is larger than $\zeta_W(1)$.)

\subsection*{Integer relations}
We ran PSLQ at $110$ digits on $\zeta_W(1)$ together with $1,\omega_1,\eta_1,\pi,\operatorname{Re}z,\omega_1/\pi,
\eta_1\omega_1$, where $\omega_1$ is the real period, $\eta_1$ the corresponding quasi-period and $z$ the elliptic
logarithm of $P$, with coefficients up to $10^8$ (\texttt{anc/hunt.py}, with period data from
\texttt{anc/periods.gp}). No relation involving $\zeta_W(1)$ was found. For the two curves with a square period
lattice, $j=1728$ ($y^2=x^3-25x$ and $y^2=x^3-2x$), PSLQ returns $\pi=\eta_1\omega_1$: this is Legendre's relation
specialised to a square lattice, and $\zeta_W(1)$ does not occur in it. Within this search there is no sign of an
``elliptic Hurwitz'' reduction of $\zeta_W(1)$ to classical constants.

\section{Sums over sparse index sets}\label{sec:chains}

Fix $(E,P)$, an integer $s\ge1$ and an integer $B\ge1$. For an infinite set $A\subset\NN$ and integers $\varepsilon_n$
with $1\le|\varepsilon_n|\le B$ put
\[
\xi_A=\sum_{n\in A}\frac{\varepsilon_n}{W_n^s},\qquad \xi_{A,\le X}=\sum_{n\in A,\ n\le X}\frac{\varepsilon_n}{W_n^s},
\qquad n'(X)=\min\bigl(A\cap(X,\infty)\bigr).
\]
All constants may depend on $E,P,s,B$. We write $h=\hW$ and use Lemma~\ref{lem:growth} in the form
$\log|W_n|\le h(n^2-1)+C$ and $\log|W_n|\ge h(n^2-1)-E(n)$, $E(n)=o(n)$.

\subsection{Two lemmas}
\begin{lemma}\label{lem:tail}
As $n_0\to\infty$,
\[
\sum_{n>n_0}|W_n|^{-s}\le|W_{n_0}|^{-s}\,e^{-sh(2n_0+1)+o(n_0)} .
\]
In particular, for every infinite $A$ and $n_0\in A$,
$\sum_{n\in A,\,n\ge n_0}\varepsilon_nW_n^{-s}=\varepsilon_{n_0}W_{n_0}^{-s}\bigl(1+O(e^{-sh n_0})\bigr)$, which is nonzero
for large $n_0$.
\end{lemma}

\begin{proof}
For $n=n_0+j$, $j\ge1$, \eqref{eq:growth} gives
$|W_n|^{-s}/|W_{n_0}|^{-s}\le\exp(-sh(n^2-n_0^2)+sE(n)+sC)$, and $n^2-n_0^2\ge j(2n_0+1)$. Since $E(n)=o(n)$ and
$n_0+j\le j(n_0+1)$, we have $sE(n_0+j)\le\frac12 shj(2n_0+1)$ for $j\ge2$ and $n_0$ large. Summing over $j$, the
term $j=1$ dominates.
\end{proof}

\begin{lemma}[criterion]\label{lem:criterion}
Let $\mathcal X$ be an unbounded set of positive reals and, for $X\in\mathcal X$, let $Q_X\ge1$ be an integer with
$Q_X\,\xi_{A,\le X}\in\ZZ$. Put $G_X=sh\,n'(X)^2-sE(n'(X))$.
\begin{enumerate}
\item If $\log Q_X-G_X\to-\infty$ along $\mathcal X$, then $\xi_A\notin\QQ$.
\item If there is $\delta>0$ with $(2+\delta)\log Q_X\le G_X$ for all large $X\in\mathcal X$, then $\xi_A$ is
transcendental, and its irrationality exponent is at least $\limsup G_X/\log Q_X$.
\end{enumerate}
\end{lemma}

\begin{proof}
The tail $t_X=\xi_A-\xi_{A,\le X}$ is nonzero for large $X$ and $|t_X|\le2B|W_{n'(X)}|^{-s}\le2B\,e^{-G_X+sh}$ by
Lemma~\ref{lem:tail}; also $t_X\to0$ as $X\to\infty$. Hence the rationals $\xi_{A,\le X}$ ($X\in\mathcal X$) take
infinitely many values, and $Q_X\to\infty$ along $\mathcal X$: if $Q_X\le Q_0$ for infinitely many $X$, the
corresponding $\xi_{A,\le X}$ would lie in the finite set $(Q_0!)^{-1}\ZZ\cap[\xi_A-1,\xi_A+1]$ and still converge to
$\xi_A$ without being equal to it. (1) If $\xi_A=a/b$, then $bQ_Xt_X$ is a nonzero integer of absolute value
$\le 2Bb\,e^{sh}e^{\log Q_X-G_X}\to0$, a contradiction. (2) Since $Q_X\to\infty$, the hypothesis implies that of (1),
so $\xi_A\notin\QQ$. Moreover $|\xi_A-\xi_{A,\le X}|\le Q_X^{-2-\delta/2}$ for large $X$, and writing
$\xi_{A,\le X}=p/q$ in lowest terms, $q\le Q_X$ and $|\xi_A-p/q|\le q^{-2-\delta/2}$. These are infinitely many
distinct rational approximations, so by Roth's theorem \cite{Roth55} $\xi_A$ is not algebraic. The last statement
is the definition of the irrationality exponent.
\end{proof}

\subsection{Chains and lacunary sets}
\begin{theorem}\label{thm:chain}
Let $n_1<n_2<\cdots$ with $n_k\mid n_{k+1}$ for all $k$, and $A=\{n_k\}$. Then $\xi_A$ is transcendental, and its
irrationality exponent is at least $4$.
\end{theorem}

\begin{proof}
Take $\mathcal X=\{n_k\}$ and $Q_{n_k}=|W_{n_k}|^s$, which is a common denominator of $\xi_{A,\le n_k}$ because
$W_{n_j}\mid W_{n_k}$ for $j\le k$. Then $\log Q_{n_k}\le shn_k^2+sC$ and, since $n_{k+1}\ge2n_k$,
$G_{n_k}=shn_{k+1}^2-o(n_{k+1})\ge(4-o(1))\log Q_{n_k}$. Apply Lemma~\ref{lem:criterion}(2).
\end{proof}

\begin{remark}\label{rem:chainfast}
If $n_{k+1}/n_k\to\infty$ along the chain (for instance $n_k=k!$), the same proof shows that $\xi_A$ is a Liouville
number. In the nodal stratum the analogue of Theorem~\ref{thm:chain} is false. D'Ocagne's identity for $Q=1$ gives
$U_{2m-1}U_m-U_{2m}U_{m-1}=U_m$, i.e.\ $1/U_{2m}=U_{2m-1}/U_{2m}-U_{m-1}/U_m$; telescoping over $m=2^k$,
\[
\sum_{k\ge0}\frac1{U_{2^k}(t)}=1+\lim_{n\to\infty}\frac{U_{2^n-1}(t)}{U_{2^n}(t)}=1+\frac{t-\sqrt{t^2-4}}2 ,
\]
which for $t=3$ is the Millin series (as $F_{2^k}=U_{2^{k-1}}(3)$ for $k\ge1$). The argument above only gives exponent
$2$ there, because $\log|U_n(t)|$ is linear in $n$. The quadratic growth of an EDS is what makes
Theorem~\ref{thm:chain} work.
\end{remark}

Without divisibility, a common denominator of $\xi_{A,\le X}$ is the product of the $|W_n|^s$, $n\in A\cap[1,X]$.

\begin{theorem}\label{thm:ratio}
Let $n_1<n_2<\cdots$ and $A=\{n_k\}$.
\begin{enumerate}
\item If there is $\epsilon>0$ with $n_{k+1}^2\ge(1+\epsilon)\sum_{j\le k}n_j^2$ for all large $k$, in particular if
$\liminf n_{k+1}/n_k>\sqrt2$, then $\xi_A\notin\QQ$.
\item If $\liminf n_{k+1}/n_k>\sqrt3$, then $\xi_A$ is transcendental.
\end{enumerate}
\end{theorem}

\begin{proof}
Take $Q_{n_k}=\prod_{j\le k}|W_{n_j}|^s$, so $\log Q_{n_k}\le sh\sum_{j\le k}n_j^2+skC$. Under (1),
$G_{n_k}-\log Q_{n_k}\ge sh\frac{\epsilon}{1+\epsilon}n_{k+1}^2-o(n_{k+1})-skC\to\infty$, because $n_k$ grows at least
geometrically and so $k=O(\log n_{k+1})$. If $n_{j+1}/n_j\ge r>\sqrt2$ for $j\ge j_0$, then
$\sum_{j\le k}n_j^2\le O(1)+n_k^2/(1-r^{-2})$ and $n_{k+1}^2/\sum_{j\le k}n_j^2\ge(r^2-1)(1-o(1))$, which exceeds
$1+\epsilon$ for some $\epsilon>0$; this gives (1), and for $r>\sqrt3$ the same estimate gives
$G_{n_k}\ge(r^2-1-o(1))\log Q_{n_k}$ with $r^2-1>2$, so Lemma~\ref{lem:criterion}(2) applies.
\end{proof}

\subsection{Two chains}
\begin{theorem}\label{thm:twochains}
Let $a,b\ge2$ be multiplicatively independent integers and
$\alpha=\sum_{k\ge0}W_{a^k}^{-s}$, $\beta=\sum_{k\ge0}W_{b^k}^{-s}$. Then $1,\alpha,\beta$ are linearly independent over
$\QQ$. In particular this holds for $1$, $\sum_kW_{2^k}^{-s}$, $\sum_kW_{3^k}^{-s}$.
\end{theorem}

\begin{proof}
Suppose $c_0+c_1\alpha+c_2\beta=0$ with integers $c_i$ not all zero. By Theorem~\ref{thm:chain}, $\alpha$ and $\beta$
are irrational, so $c_1\ne0$ and $c_2\ne0$. Let $p_N=\sum_{k\le N}W_{a^k}^{-s}$, $r_M=\sum_{k\le M}W_{b^k}^{-s}$,
$t_N=\alpha-p_N$, $u_M=\beta-r_M$, and $Q=|W_{a^N}W_{b^M}|^s$. By divisibility $Qp_N,Qr_M\in\ZZ$, so
\[
I_{N,M}=Q(c_0+c_1p_N+c_2r_M)=-Q(c_1t_N+c_2u_M)\in\ZZ .
\]
Write $X=a^N$ and $\rho=b^{2M}/a^{2N}$. By Lemmas~\ref{lem:growth} and \ref{lem:tail}, as $N,M\to\infty$,
\begin{align*}
\log(Q|t_N|)&=shX^2\,(1+\rho-a^2)+o(X^2+b^{2M}),\\
\log(Q|u_M|)&=shX^2\,(1+\rho-b^2\rho)+o(X^2+b^{2M}),\\
\log(|u_M|/|t_N|)&=shX^2\,(a^2-b^2\rho)+o(X^2+b^{2M}).
\end{align*}
Choose $\delta>0$ so small that
$\rho_0=(1+\delta)\max\bigl(\frac1{b^2-1},\frac{a^2}{b^2}\bigr)<\rho_1=(1-\delta)(a^2-1)$; this is possible because
$\frac1{b^2-1}\le\frac13<a^2-1$ and $\frac{a^2}{b^2}<a^2-1$ (as $a^2\ge4>\frac{b^2}{b^2-1}$). For $\rho\in[\rho_0,\rho_1]$
the three coefficients $1+\rho-a^2$, $1-(b^2-1)\rho$ and $a^2-b^2\rho$ are bounded above by a negative constant. Hence
along pairs $(N,M)$ with $\rho\in[\rho_0,\rho_1]$ we get $Q|c_1t_N|\to0$, $Q|c_2u_M|\to0$ and $|c_2u_M|=o(|c_1t_N|)$.
So $I_{N,M}$ is a nonzero integer tending to $0$, a contradiction, provided such pairs exist for infinitely many $N$.

They do: $\log\rho=2\log b\,(M-N\theta)$ with $\theta=\log a/\log b\notin\QQ$. The condition
$\rho\in[\rho_0,\rho_1]$ says $M-N\theta\in J$ for a fixed interval $J$ of positive length. Choose $c\in\ZZ$ such that
$(c-J)\cap(0,1)$ contains an open interval $J'$. By Kronecker's theorem the fractional parts $\{N\theta\}$ lie in $J'$
for infinitely many $N$, and then $M=\lfloor N\theta\rfloor+c$ satisfies $M-N\theta=c-\{N\theta\}\in J$.
\end{proof}

For $(a,b)=(2,3)$ the admissible window is $4/9<\rho<3$, of logarithmic width $\log(27/4)<\log9$; so not every $N$ has
a partner $M$, and the Kronecker step is needed.

\begin{remark}\label{rem:manychains}
The same argument applies to chains with bases $a_1,\dots,a_r$ when the system ``$\sum_j\rho_j<a_i^2\rho_i$ for all
$i$, and one $a_{i}^2\rho_{i}$ is strictly smallest'' has solutions $\rho_j=a_j^{2N_j}/a_1^{2N_1}$ for infinitely many
$N_1$. With all $\rho_j$ near $1$ this needs $a_i^2>r$, and in addition a simultaneous approximation property of
$\log a_1/\log a_j$ ($j\ge2$) that is not automatic for $r\ge3$; it holds trivially when the admissible region contains
a box of side $2\log a_j$ in each coordinate $\log\rho_j$. We do not pursue this.
\end{remark}

\begin{remark}[several points; Subspace Theorem]\label{rem:subspace}
For chains of ratio $m$ at several points, or for the $k+1$ columns $\{2^j3^a:a\ge0\}$, $j\le k$, of the $3$-smooth
numbers, one can apply Schmidt's Subspace Theorem \cite{Sch80} to the linear forms
$x_0,\ x_0T_j-x_j$ instead of Liouville's inequality. The exponent count (dimension $k+2$ times the common cost, against
the sum of the gains) is favourable for chains of ratio $m$ at $d\le m^2-2$ points, and for up to ten columns
$\{2^j3^a\}$, $j\le9$ (cost/gain ratio $0.946$ at $k=9$, computed with \texttt{anc/unions.py}). This would give the
$\overline\QQ$-linear independence of $1,T_0,\dots,T_k$. We have \emph{not} carried out the analysis of the exceptional
subspaces: one must show that no proper rational subspace contains infinitely many of the approximation vectors, which
requires excluding relations among the tails of different chains at the same index scale. We therefore state no theorem
here.
\end{remark}

\subsection{Finite unions of chains in the 3-smooth numbers}
For a divisor $g$ of both $L$ and $x$ we have $\lcm(L,x)\mid Lx/g$. Iterating this over the tops of the columns gives a
denominator bound that uses divisibility only.

\begin{theorem}\label{thm:unions}
$\xi_A\notin\QQ$ for $A=\{2^a:a\ge0\}\cup\{3\cdot2^a:a\ge0\}$ and for $A=\{2^j3^a:0\le j\le3,\ a\ge0\}$.
\end{theorem}

\begin{proof}
We apply Lemma~\ref{lem:criterion}(1). Every element of $A\cap[1,X]$ divides the top element of its column below $X$,
so $Q_X=\lcm\{|W_n|:n\text{ a column top}\}^s$ is a common denominator.

\emph{First set.} Let $X=2^\ell$, $\ell\ge2$. The column tops are $2^\ell$ and $3\cdot2^{\ell-2}$, and $W_{2^{\ell-2}}$
divides both $W_{2^\ell}$ and $W_{3\cdot2^{\ell-2}}$. So
$Q_X\le|W_{2^\ell}W_{3\cdot2^{\ell-2}}/W_{2^{\ell-2}}|^s$ and, by \eqref{eq:growth},
\[
\log Q_X\le sh\bigl(4^\ell+9\cdot4^{\ell-2}-4^{\ell-2}\bigr)+o(4^\ell)=\tfrac32\,sh\,4^\ell+o(4^\ell).
\]
The next element is $n'(X)=3\cdot2^{\ell-1}$, so $G_X=\frac94sh4^\ell-o(4^\ell)$ and $\log Q_X-G_X\to-\infty$.

\emph{Second set.} Let $X=4\cdot3^\ell$, $\ell\ge1$. The column tops are $3^{\ell+1}$, $2\cdot3^\ell$, $4\cdot3^\ell$,
$8\cdot3^{\ell-1}$, and there is no element of $A$ in $(4\cdot3^\ell,6\cdot3^\ell)$, so $n'(X)=2\cdot3^{\ell+1}$.
Adding the tops one at a time, with the common divisors $W_{3^\ell}$, $W_{2\cdot3^\ell}$ and $W_{4\cdot3^{\ell-1}}$
respectively,
\[
Q_X\le\Bigl|\frac{W_{3^{\ell+1}}\,W_{2\cdot3^\ell}\,W_{4\cdot3^\ell}\,W_{8\cdot3^{\ell-1}}}
{W_{3^\ell}\,W_{2\cdot3^\ell}\,W_{4\cdot3^{\ell-1}}}\Bigr|^s,
\]
so that
$\log Q_X\le sh\,9^\ell\bigl(9+3+12+\tfrac{48}9\bigr)+o(9^\ell)=\tfrac{88}3sh\,9^\ell+o(9^\ell)$, while
$G_X=36\,sh\,9^\ell-o(9^\ell)$. The ratio is $\frac{88/3}{36}=\frac{22}{27}<1$.
\end{proof}

\begin{remark}\label{rem:unionlimits}
The exponent of the bound in the proof is the $J_2$-mass $\sum_{n\in D}J_2(n)$ of the divisor-closed set
$D=A\cap[1,X]$, where $J_2(n)=n^2\prod_{p\mid n}(1-p^{-2})$ is Jordan's totient. The ratio $\min_X(\text{mass})/n'(X)^2$
is periodic under $X\mapsto2X$ (resp.\ $X\mapsto3X$), so it can be computed over one period: exactly for the two sets of Theorem~\ref{thm:unions}
(\texttt{anc/check\_unions\_exact.py}) and in floating point otherwise (\texttt{anc/unions.py}). For $k+1$ columns $\{3^j2^a\}$, $j\le k$, the values are $\frac14,\frac23$ and
then $1.031$, $1.448$; for $k+1$ columns $\{2^j3^a\}$, $j\le k$, they are $\frac19,\frac13,0.593,\frac{22}{27}$ and then
$1.115$. So the method of Theorem~\ref{thm:unions} stops at its two sets. What stops is the bound for the
common denominator: under (SD), $sh$ times the $J_2$-mass equals $\log\lcm\{|W_n|^s:n\in D\}$ up to
$O(\#D\,(\log X)^{C+2})$, by Lemma~\ref{lem:lcm} and the argument of Proposition~\ref{prop:N1}(2), so no smaller
common denominator of all the terms exists. For
the reduced denominators of these partial sums we prove no matching lower bound; the argument of
Proposition~\ref{prop:smooth}(2) bounds them below by the $J_2$-mass of the column tops alone. The exponents
$\frac32$ and $\frac{27}{22}$ are below $2$, so we do not get transcendence.
\end{remark}

\subsection{Divisor towers}
\begin{theorem}\label{thm:tower}
Let $M_1<M_2<\cdots$ be positive integers with $M_K\mid M_{K+1}$ such that every prime factor of $M_{K+1}/M_K$ exceeds
$M_K$. Let $A=\bigcup_K\Div(M_K)$ be the set of all divisors of all $M_K$. Then $\xi_A\notin\QQ$.
\end{theorem}

\begin{proof}
First, $A\cap[1,M_K]=\Div(M_K)$. Indeed, let $n\in A$, $n\le M_K$, say $n\mid M_L$ with $L>K$. Then $M_L=M_KR$ where every
prime factor of $R$ exceeds $M_K$; in particular $\gcd(M_K,R)=1$. Write $n=n_1n_2$ with $n_1\mid M_K$, $n_2\mid R$. If
$n_2>1$ then $n\ge n_2>M_K$, a contradiction. So $n\mid M_K$.

Hence $Q_{M_K}=|W_{M_K}|^s$ is a common denominator of $\xi_{A,\le M_K}$, and $\log Q_{M_K}\le shM_K^2+sC$. Let
$n'=n'(M_K)\ge M_K+1$. Then $G_{M_K}-\log Q_{M_K}\ge sh(n'^2-M_K^2)-sE(n')-sC\ge shn'-sE(n')-sC\to\infty$, since
$n'^2-M_K^2\ge n'$ and $E(n)=o(n)$. Apply Lemma~\ref{lem:criterion}(1).
\end{proof}

Here the gain is only $e^{-2shM_K}$, coming from the gap of length $1$ after $M_K$, so Theorem~\ref{thm:tower} needs the
lower bound of Lemma~\ref{lem:growth} with $E(n)=o(n)$, that is, David's theorem. In the nodal stratum the same
argument gives a factor of size about $\alpha^{-s}$, where $\alpha>1$ is the growth rate of $|W_n|$ there, instead of
$e^{-2shM_K}$, and this does not tend to $0$.

\begin{proposition}\label{prop:towerdensity}
\begin{enumerate}
\item Every set $A$ as in Theorem~\ref{thm:tower} has natural density $0$.
\item There are towers with $\#(A\cap[1,X])\gg X/\log X$ for infinitely many $X$.
\item More generally, for every function $f$ with $f(X)\to\infty$ there are towers with
$\#(A\cap[1,X])\ge X/f(X)$ for infinitely many $X$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Phi(y,z)$ be the number of $n\le y$ all of whose prime factors exceed $z$. We use the standard sieve estimates
$\Phi(y,z)\ll y/\log z$ for $y\ge z\ge2$, and $\Phi(y,z)\gg y/\log z$ for $y\ge z^2$, $z\ge2$. Both follow from
Buchstab's asymptotic formula \cite[Ch.~III.6]{Ten15}, $\Phi(y,z)=(y\,\omega(u)-z)/\log z
+O(y/(\log z)^2)$ for $y\ge z\ge2$, $u=\log y/\log z$, since Buchstab's function $\omega$ is continuous and positive
on $[1,\infty)$ with $\omega(u)=1/u$ on $[1,2]$ and $\omega(u)\to e^{-\gamma}$ (loc.\ cit.), so that
$c_0=\inf_{u\ge1}\omega(u)>0$ and $\omega\le1$; for $y\ge z^2$ the main term is at least $(c_0y-\sqrt y)/\log z$,
which dominates the error term once $z$ is large (for bounded $z$ both bounds are elementary).

(1) Let $M_K\le X<M_{K+1}$. As in the proof of Theorem~\ref{thm:tower}, every $n\in A\cap[1,X]$ has the form $n=dm$
with $d\mid M_K$ and all prime factors of $m$ larger than $M_K$. If $X/d<M_K$ then $m=1$. Hence
\begin{align*}
\#(A\cap[1,X])&\le\sum_{d\mid M_K,\ d\le X/M_K}\Phi(X/d,M_K)+\tau(M_K)\\
&\ll\frac{X}{\log M_K}\cdot\frac{\sigma(M_K)}{M_K}+\tau(M_K)\ll X\,\frac{\log\log M_K}{\log M_K}+X^{o(1)},
\end{align*}
using $\sigma(M)/M\ll\log\log M$ and $\tau(M)=M^{o(1)}$. Since $M_K\to\infty$ as $X\to\infty$, the density is $0$.

(2) Define $M_1=2$ and $M_{K+1}=M_K\prod_{M_K<p\le M_K^2}p$. The condition of Theorem~\ref{thm:tower} holds, and every
prime in $(M_K,M_K^2]$ belongs to $A$. With $X=M_K^2$ the prime number theorem gives
$\#(A\cap[1,X])\ge\pi(X)-\pi(\sqrt X)\gg X/\log X$.

(3) Let $c>0$ be the implied constant in the lower sieve bound. Choose $Y_K\ge M_K^2$ so large that
$\log M_K\le c\,f(Y_K)$, and put $M_{K+1}=M_K\prod_{M_K<p\le Y_K}p^{\lfloor\log Y_K/\log p\rfloor}$. Every $m\le Y_K$ whose prime factors
all exceed $M_K$ divides $M_{K+1}$, hence lies in $A$, so $\#(A\cap[1,Y_K])\ge\Phi(Y_K,M_K)\ge cY_K/\log M_K\ge
Y_K/f(Y_K)$.
\end{proof}

So the index sets of Theorem~\ref{thm:tower} can be much denser than chains or finite unions of chains, which have
$O(\log X)$ elements up to $X$, and denser than the $3$-smooth numbers, which have $\asymp(\log X)^2$; but they are
always of density zero. The method needs every element of $A$ below $M_K$ to divide $M_K$, so that the partial sum has
the denominator of a single term; this is what fails for the full sum and for the $3$-smooth numbers
(Section~\ref{sec:obstructions}).

\section{A function-field analogue}\label{sec:pencil}

Consider the pencil
\[
E_T:\ y^2+y=x^3+Tx,\qquad P=(0,0),
\]
over $\QQ(T)$; for $T=-1$ it is the curve $37a$ with the point of Table~\ref{tab:curves}. The division polynomials give
$W_n(T)=\psi_n(P)\in\ZZ[T]$ with
\[
W_1=1,\quad W_2=1,\quad W_3=-T^2,\quad W_4=-2T^3-1,
\]
and the recurrence \eqref{eq:eds} (division by $W_2=1$ is harmless). Since $\deg W_n\to\infty$, the series
\[
S_s(T)=\sum_{n\ge1}\frac1{W_n(T)^s}
\]
converges in the field $\QQ((T^{-1}))$ of formal Laurent series in $T^{-1}$.

\begin{lemma}\label{lem:pencilLC}
For $n\ge1$ let $d_n=\lfloor n^2/4\rfloor-[2\mid n]$. Then $\deg W_n=d_n$, and the leading coefficient $c_n$ of $W_n$ is
\[
c_{2j+1}=(-1)^j,\qquad c_{2j}=(-1)^{j+1}j .
\]
\end{lemma}

\begin{proof}
The cases $n\le4$ are read off above. For $n\ge5$ we use \eqref{eq:eds} in the two forms
$W_{2r+1}=W_{r+2}W_r^3-W_{r-1}W_{r+1}^3$ ($r\ge2$) and $W_{2r}=W_r\bigl(W_{r+2}W_{r-1}^2-W_{r-2}W_{r+1}^2\bigr)$
($r\ge3$), and induct on $n$. Write $D(\cdot)$ for the degree predicted by $d$.
\begin{itemize}
\item $n=4k+1$ ($r=2k$, $k\ge1$): $D(W_{2k+2}W_{2k}^3)=4k^2+2k-3$ and $D(W_{2k-1}W_{2k+1}^3)=4k^2+2k=d_{4k+1}$. The second
term dominates, and $c_{4k+1}=-c_{2k-1}c_{2k+1}^3=-(-1)^{k-1}(-1)^{3k}=1$.
\item $n=4k+3$ ($r=2k+1$, $k\ge1$): $D(W_{2k+3}W_{2k+1}^3)=4k^2+6k+2=d_{4k+3}$ and $D(W_{2k}W_{2k+2}^3)=4k^2+6k-1$. The
first term dominates, and $c_{4k+3}=c_{2k+3}c_{2k+1}^3=(-1)^{k+1}(-1)^{3k}=-1$.
\item $n=4k$ ($r=2k$, $k\ge2$): both products in the bracket have degree $d_{2k+2}+2d_{2k-1}=d_{2k-2}+2d_{2k+1}$, and with
$d_{2k}$ the total is $4k^2-1=d_{4k}$. The leading coefficient is
$c_{2k}(c_{2k+2}c_{2k-1}^2-c_{2k-2}c_{2k+1}^2)=c_{2k}(c_{2k+2}-c_{2k-2})
=(-1)^{k+1}k\cdot(-1)^k\,2=-2k=c_{4k}$, which is nonzero.
\item $n=4k+2$ ($r=2k+1$, $k\ge1$): both products have total degree $4k^2+4k=d_{4k+2}$, and the leading coefficient is
$c_{2k+1}(c_{2k+3}k^2-c_{2k-1}(k+1)^2)=(-1)^k(-1)^{k+1}(k^2-(k+1)^2)=2k+1=c_{4k+2}$.
\end{itemize}
(In the last two cases we used $c_{\mathrm{odd}}^2=1$.) Since $c_n\ne0$ in every case, the predicted degrees are the
actual ones, which completes the induction.
\end{proof}

We checked Lemma~\ref{lem:pencilLC} directly for $n\le80$ (\texttt{anc/check\_pencil.py}). So, on even indices, the
leading coefficients grow like the cuspidal sequence: $|c_{2j}|=j$, while $|c_n|=1$ for odd $n$. This is only an
analogy. The $c_n$ do not themselves satisfy \eqref{eq:eds}: from $(c_2,c_3,c_4)=(1,-1,-2)$ the recurrence gives
$-1$ at $n=5$, whereas $c_5=1$, because only one of the two products contributes in degree $d_5$. Nor is the
reduction at $T=\infty$ cuspidal in the sense of Section~\ref{sec:intro}: $j(E_T)=110592\,T^3/(64T^3+27)$ tends to
$1728$, and in the parameter $1/T$ the reduction is additive of Kodaira type $\mathrm{III}^*$ (the minimal
discriminant has valuation $9$), with potentially good reduction.

\begin{theorem}\label{thm:pencil}
For every $s\ge1$ the series $S_s(T)\in\QQ((T^{-1}))$ is transcendental over $\QQ(T)$.
\end{theorem}

\begin{proof}
Put $z=T^{-1}$. By Lemma~\ref{lem:pencilLC}, $W_n(T)=c_nT^{d_n}(1+z\,g_n(z))$ with $g_n\in c_n^{-1}\ZZ[z]$, so
$W_n^{-s}=c_n^{-s}z^{sd_n}(1+zg_n)^{-s}$ has all its coefficients in $\ZZ[1/c_n]$.

Fix a prime $p$ and consider the coefficient $a$ of $z^{s(p^2-1)}$ in $S_s$. Only $n$ with $d_n\le p^2-1$ contribute.
Among these, $p\mid c_n$ only for $n=2p$: indeed $p\mid c_n$ forces $n=2j$ with $p\mid j$, and $d_{2j}=j^2-1\le p^2-1$
forces $j=p$. The contribution of $n=2p$ is its leading coefficient $c_{2p}^{-s}=\pm p^{-s}$, and all other
contributions are $p$-integral. Hence $\ord_p a=-s$.

So infinitely many primes occur in the denominators of the coefficients of $S_s$, as a power series in $z$. By Eisenstein's theorem, a power series in
$\QQ[[z]]$ that is algebraic over $\QQ(z)$ has coefficients whose denominators involve only finitely many primes
\cite{Eis52,DvdP92}. Therefore $S_s$ is transcendental over $\QQ(z)=\QQ(T)$.
\end{proof}

For $s=1$ and $p\le13$ the code confirms that the first coefficient of $S_1$ with $p$ in its denominator is the
coefficient of $z^{p^2-1}$, with $\ord_p=-1$.

\begin{remark}\label{rem:pencil}
Theorem~\ref{thm:pencil} has no direct consequence for the real numbers $\zeta_W(s)$ at integer specialisations $T=t$;
it uses only the leading coefficients at $T=\infty$, whose even-index part $|c_{2j}|=j$ grows like the cuspidal
sequence $W_n=n$. It is the analogue, in a function field of characteristic $0$, of the transcendence of $\sum_nz^{n^2}/n$, and
it shows that no algebraic relation over $\QQ(T)$ holds uniformly in the pencil. In characteristic $p$ the analogous
question is different in kind (Christol's theorem \cite{CKMR80}); see Section~\ref{sec:questions}.
\end{remark}

\section{The elliptic Cauchy determinant}\label{sec:cauchy}

Let $[x]$ be a nonzero entire odd function satisfying the Riemann relation
\begin{equation}\label{eq:riemann}
[x+y][x-y][u+v][u-v]=[x+u][x-u][y+v][y-v]-[x+v][x-v][y+u][y-u].
\end{equation}
Up to the transformations $[x]\mapsto e^{ax^2+b}[cx]$ the solutions are $\sigma(x)$, $\sin x$ and $x$; this
classical fact is recalled in \cite[\S1]{KN03}, with a reference to \cite{WW27}. Frobenius \cite{Fro82} proved the elliptic Cauchy determinant; in the form of
\cite[Theorem~1.1]{KN03} it reads
\begin{equation}\label{eq:frobenius}
\det_{1\le i,j\le K}\Bigl(\frac{[\lambda+z_i+w_j]}{[\lambda][z_i+w_j]}\Bigr)
=\frac{[\lambda+\sum_i(z_i+w_i)]}{[\lambda]}\cdot\frac{\prod_{i<j}[z_i-z_j][w_i-w_j]}{\prod_{i,j}[z_i+w_j]} .
\end{equation}
For $[x]=x$ and $\lambda\to\infty$ this is Cauchy's determinant.

By \eqref{eq:ward}, $W_n=[n]$ for the function $[x]=e^{ax^2+b}\sigma(xz)$ with $a=i\pi-\log\sigma(z)$ and $b=-i\pi$
(any branch of the logarithm), which satisfies \eqref{eq:riemann}; at integer arguments the Riemann relation becomes
\eqref{eq:eds3}. Substituting integers into \eqref{eq:frobenius} gives
an identity between terms of the EDS.

\begin{theorem}\label{thm:cauchy}
Let $W_n=\psi_n(P)$ be as in the introduction, extended to $\ZZ$ by $W_{-n}=-W_n$ (so $W_n\ne0$ for $n\ne0$). Let $K\ge1$, $k\ge1$, and let $a_1,\dots,a_K$ and $b_1,\dots,b_K$ be integers with
$a_i+b_j\ne0$ for all $i,j$. Then
\begin{equation}\label{eq:cauchygen}
\det_{1\le i,j\le K}\Bigl(\frac{W_{a_i+b_j-k}}{W_{a_i+b_j}}\Bigr)=(-W_k)^{K-1}\,W_{\sum_i(a_i+b_i)-k}\,
\frac{\prod_{i<j}W_{a_i-a_j}W_{b_i-b_j}}{\prod_{i,j}W_{a_i+b_j}} .
\end{equation}
In particular, for integers $m\ge0$, $k\ge1$ and $N=K(K-1)+K(m+k)-k$,
\begin{equation}\label{eq:cauchy}
\det_{0\le i,j<K}\Bigl(\frac{W_{i+j+m}}{W_{i+j+m+k}}\Bigr)=(-1)^{K+1}\,
\frac{W_k^{K-1}\,W_N\prod_{0\le i<j<K}W_{j-i}^2}{\prod_{0\le i,j<K}W_{i+j+m+k}} .
\end{equation}
\end{theorem}

\begin{proof}
By \eqref{eq:ward}, $W_n=[n]$ for the function $[x]=e^{ax^2+b}\sigma(xz)$ above. Put $\lambda=-k$, $z_i=a_i$, $w_j=b_j$ in \eqref{eq:frobenius}; the
denominators are nonzero because $W$ has no zero at nonzero indices. Multiplying both sides by $[\lambda]^K=(-W_k)^K$
gives \eqref{eq:cauchygen}. For \eqref{eq:cauchy} take $a_i=i$, $b_j=j+m+k$ ($0\le i,j<K$); then
$\sum_i(a_i+b_i)-k=N$, $\prod_{i<j}W_{a_i-a_j}W_{b_i-b_j}=\prod_{i<j}W_{j-i}^2$, and
$(-W_k)^{K-1}=(-1)^{K+1}W_k^{K-1}$.
\end{proof}

We verified \eqref{eq:cauchy} with exact rational arithmetic for $1\le K\le6$, $0\le m\le3$, $1\le k\le4$, including the
sign, on $37a$, $y^2=x^3-2x$ ($W_2=2$), $y^2=x^3-2$ ($W_2=10$) and $389a$ ($W_2=3$), and \eqref{eq:cauchygen} for $40$
random choices of $(a_i)$, $(b_j)$, $k$ on each of these curves (\texttt{anc/check\_cauchy.py}). The factor
$W_k^{K-1}$ is invisible on $37a$ for $k\le3$, where $W_2=1$ and $W_3=-1$.

\begin{remark}[literature]\label{rem:cauchylit}
We did not find \eqref{eq:cauchygen} or \eqref{eq:cauchy} stated for elliptic divisibility sequences. The
determinants of EDS and Somos sequences that we found in the literature are Hankel determinants of auxiliary sequences:
the terms of an EDS or Somos-4 sequence occur as Hankel determinants of continued-fraction or moment sequences
\cite{vdP05,Xin09,Yur14}, and the bilinear relations are written via the $\sigma$-function in \cite{Hon05}. Frobenius'
identity itself is classical \cite{Fro82}, and its specialisations to arithmetic progressions are the basic tool of
the theory of elliptic hypergeometric series (cf.\ \cite{KN03}). Since \eqref{eq:cauchy} is a direct substitution, it
may well be known to experts; we make no priority claim.
\end{remark}

\begin{remark}[the three strata]\label{rem:strata}
The three solutions of \eqref{eq:riemann} match the three strata of Conjecture~\ref{conj:E}: $[x]=x$ gives $W_n=n$
and \eqref{eq:cauchy} becomes a classical Cauchy determinant; $[x]=\sinh(rx)/\sinh r$ gives $W_n=U_n(2\cosh r)$ and a
$q$-Cauchy determinant; $[x]=e^{ax^2+b}\sigma(xz)$ gives the smooth case. So Theorem~\ref{thm:cauchy} holds verbatim in the two degenerate
strata, and by Ward's theorem \cite{Ward48} (every nonsingular EDS over $\CC$ is $\lambda^{n^2-1}\sigma(nz)/\sigma(z)^{n^2}$)
for every EDS whose associated cubic is smooth. Determinants with product structure underlie the Hankel-determinant
proofs in the nodal stratum \cite{Kri26,KriL,KriB}. The next section computes the archimedean size of \eqref{eq:cauchy} exactly in
terms of gauge weights, and gives a heuristic reason why, in the smooth stratum, identities of this kind should not
produce good rational approximations to $\zeta_W(s)$.
\end{remark}

\section{Obstructions}\label{sec:obstructions}

The results of Section~\ref{sec:chains} all compare a common denominator of a partial sum with the first omitted term.
For the full sum this comparison fails by a whole power of $N$ (Proposition~\ref{prop:N1}, proved). The natural
source of better approximations, identities like Theorem~\ref{thm:cauchy}, appears to gain too little; here we prove
the size computation (Proposition~\ref{prop:weight}, \eqref{eq:cancel}), while the general conclusion is a heuristic
(Remark~\ref{rem:N2}). Write
$h=\hW$ and $S_N=\sum_{n\le N}W_n^{-1}$.

\subsection{N1: denominators of partial sums}\label{subsec:N1}
\begin{proposition}\label{prop:N1}
\begin{enumerate}
\item $\den(S_N)$ divides $L_N=\lcm(W_1,\dots,W_N)$.
\item If $W$ satisfies \textup{(SD)}, then
\[
\log L_N=h\sum_{n\le N}J_2(n)+O\bigl(N(\log N)^{C+1}\bigr)=\frac{h}{3\zeta(3)}N^3+O(N^2).
\]
\item If $W$ satisfies \textup{(SD)}, then for all integers $c_1,\dots,c_N$ and every prime $p\in(N/2,N]$, the
denominator of $\sum_{n\le N}c_n/W_n$ is divisible by $W_p/\gcd(W_p,c_p)$. In particular
$\prod_{N/2<p\le N}|W_p|$ divides $\den(S_N)$, and
\[
\log\den(S_N)\ \ge\ \Bigl(\frac7{24}+o(1)\Bigr)\frac{hN^3}{\log N}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(1) is clear. (2) By Lemma~\ref{lem:lcm}, $\log L_N=\sum_{n\le N}\log|\Phi_n|$, and by Möbius inversion of
\eqref{eq:growth}, $\log|\Phi_n|=\sum_{d\mid n}\mu(n/d)\log|W_d|=h\bigl(J_2(n)-[n=1]\bigr)+O(\tau(n)(\log n)^C)$. Summing,
and using $\sum_{n\le N}J_2(n)=\sum_d\mu(d)\sum_{e\le N/d}e^2=N^3/(3\zeta(3))+O(N^2)$, gives (2). (3) Let $p\in(N/2,N]$ be
prime and $n\le N$, $n\ne p$. Then $\gcd(n,p)=1$, so $\gcd(W_n,W_p)=|W_1|=1$ by (SD). Hence for a prime $q\mid W_p$
every term $c_n/W_n$ with $n\ne p$ is $q$-integral, and the $q$-adic valuation of the sum is
$\ord_q(c_p)-\ord_q(W_p)$ whenever this is negative. The $W_p$ for different $p$ are coprime. Finally
$\sum_{N/2<p\le N}\log|W_p|=h\sum_{N/2<p\le N}p^2+O(N(\log N)^C)$, and $\sum_{N/2<p\le N}p^2\sim\frac78\cdot
\frac{N^3}{3\log N}$ by the prime number theorem.
\end{proof}

So any rational approximation to $\zeta_W(1)$ obtained by truncating the series, or more generally any approximation
$\sum_{n\le N}c_n/W_n$ with integer weights in which the $c_p$, $N/2<p\le N$, do not absorb most of $W_p$, has
denominator at least $e^{(7/24)hN^3/\log N}$, while its distance to $\zeta_W(1)$ is only about $e^{-hN^2}$. Liouville's
inequality cannot be fed this way; if $\zeta_W(1)=a/b$, approximants proving a contradiction must come from outside the
series (functional equations, Pad\'e-type constructions, or arithmetic of auxiliary functions). The same holds for
every $s$, with $W_p^s$.

Numerically the reduced denominator is close to the upper bound $L_N$, not the lower bound:
\begin{center}
\footnotesize
\begin{tabular}{@{}rcccccc@{}}
\toprule
& \multicolumn{3}{c}{$37a$, $(0,0)$} & \multicolumn{3}{c}{$y^2=x^3-2x$, $(-1,1)$}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}
$N$ & $L_N/\den S_N$ & $\frac{\log\den S_N}{hN^3}$ & $\frac{\log\den S_N}{h\sum_{n\le N}J_2(n)}$
& $L_N/\den S_N$ & $\frac{\log\den S_N}{hN^3}$ & $\frac{\log\den S_N}{h\sum_{n\le N}J_2(n)}$\\
\midrule
$20$ & $3$ & $0.2828$ & $0.9524$ & $1$ & $0.2965$ & $0.9983$\\
$40$ & $217$ & $0.2811$ & $0.9838$ & $79$ & $0.2854$ & $0.9987$\\
$80$ & $1$ & $0.2819$ & $0.9996$ & $5$ & $0.2820$ & $0.9999$\\
$120$ & $5$ & $0.2798$ & $0.9997$ & $1127$ & $0.2799$ & $0.9999$\\
$160$ & $27$ & $0.2793$ & $0.9996$ & $26623$ & $0.2794$ & $1.0000$\\
\bottomrule
\end{tabular}
\end{center}
Here $1/(3\zeta(3))=0.2773$ (\texttt{anc/check\_lcm.py}). The quotient $L_N/\den S_N$ stays small, but we see no
reason for it to be bounded.

\subsection{N2: gauge weight and archimedean size}\label{subsec:N2}
The archimedean size of a monomial in the $W_n$ is determined, up to logarithmic terms, by its gauge weight
(Section~\ref{subsec:gauge}).

\begin{proposition}\label{prop:weight}
For a Laurent monomial $R=\prod_iW_{n_i}^{e_i}$ ($n_i\ge1$),
\[
\log|R|=h\,\wt(R)+\sum_ie_i\bigl(\Lambda(n_iz)-\Lambda(z)\bigr),
\]
and hence $\bigl|\log|R|-h\,\wt(R)\bigr|\le\sum_i|e_i|\bigl(C+E(n_i)\bigr)$.
\end{proposition}

\begin{proof}
Multiply \eqref{eq:logW} over the factors, and use Lemma~\ref{lem:growth}.
\end{proof}

An identity that holds for every EDS (for instance one deduced from \eqref{eq:eds3} or from the Riemann relation) is
homogeneous for the gauge weight, because the gauge $W_n\mapsto a^{n^2-1}W_n$ maps EDS to EDS. Hence, by
Proposition~\ref{prop:weight}, all its terms have the same archimedean size up to factors $e^{O(\#\text{factors}\cdot
(\log n)^C)}$, and the leading Gaussian parts $e^{hn^2}$ cancel. This is the cancellation of the Gaussian
factors in \eqref{eq:logW} again: the quadratic part of $\log|W_n|$ is $h$ times the gauge weight, and the rest,
$\Lambda(nz)-\Lambda(z)$, lies between $-C-E(n)$ and $C$.

For the Cauchy determinant this is an exact computation. Each entry $W_{i+j+m}/W_{i+j+m+k}$ of \eqref{eq:cauchy} has
weight $-k(2(i+j+m)+k)$, so each of the $K!$ terms of the determinant has weight
$w_K=-kK(2K-2+2m+k)$, independent of the permutation, and so does the right-hand side. On the right-hand side the
weight is $-(K-1)(k^2-1)$ from the factor $W_k^{K-1}$ plus the bracket given by the identity (checked with
\texttt{anc/check\_quadratic.py}); the terms $-1$ cancel
\begin{multline}\label{eq:cancel}
N^2+2\sum_{0\le i<j<K}(j-i)^2-\sum_{0\le i,j<K}(i+j+m+k)^2\\
=-k\bigl(2K^2+2Kk+2Km-2K-k\bigr),
\end{multline}
in which the terms of order $K^4$ (namely $K^4+\frac16K^4-\frac76K^4$) and of order $K^3$ cancel. Therefore, for fixed
$m,k$,
\[
\log\Bigl|\det\Bigl(\frac{W_{i+j+m}}{W_{i+j+m+k}}\Bigr)\Bigr|=-hkK(2K-2+2m+k)+O\bigl(K^2(\log K)^C\bigr),
\]
which is $O(K^2(\log K)^C)$,
whereas the entries have denominators of size up to $e^{4hK^2}$, and a common denominator of all the entries is
$L_{2K+m+k}$, which under (SD) is $e^{(8/(3\zeta(3))+o(1))hK^3}$ by Proposition~\ref{prop:N1}. (It is not a common
denominator of the minors: already for $K=2$, $m=0$, $k=1$, \eqref{eq:cauchy} gives $\det=-1/W_2^2$, and on
$y^2=x^3-2$, $P=(3,5)$, where $W_2=10$, the denominator $100$ does not divide $L_5$; see
\texttt{anc/check\_hankel.py}. By \eqref{eq:cauchy} the denominators of the minors involve
$\prod_{i,j}W_{i+j+m+k}$, in which the middle index occurs $K$ times, and are larger still; this only strengthens
the heuristic below.)

\emph{Comparison with the nodal stratum.} For $W_n=U_n(t)$, $\log|U_n|=rn+O(1)$ with $t=2\cosh r$, and the same
determinant has size $\exp\bigl(r(N+2\sum_{i<j}(j-i)-\sum_{i,j}(i+j+m+k))+O(K^2)\bigr)=e^{-(2/3+o(1))rK^3}$: the linear
heights do not cancel. Meanwhile $\log\lcm(U_1,\dots,U_N)\sim3rN^2/\pi^2$ is only quadratic. So the nodal determinant
gains a cubic amount against a quadratic cost, which leaves room for the Hankel-determinant proofs of
\cite{KriL,KriB}; the elliptic determinant gains a quadratic amount against a cubic cost.

\begin{remark}[heuristic N2]\label{rem:N2}
We expect that every approximation scheme for $\zeta_W(s)$ built only from gauge-homogeneous identities among the
$W_n$ (Frobenius--Cauchy determinants, the elliptic hypergeometric summation and transformation formulas, or
combinations $\sum_ng(nP)/W_n$ with $g$ a function on $E$) achieves smallness at most $e^{-O(\text{length}^2)}$
against denominators $e^{\gg\text{length}^3/\log(\text{length})}$, and so fails by one degree. We have no proof of
this statement: neither of the two steps (that gauge-homogeneous identities can only give a quadratic gain, and that
a proof needs a cubic gain) is proved here. It is the reason we expect a proof of Conjecture~\ref{conj:E} to require a
new source of rational approximations whose archimedean gain is cubic.
A related negative observation: $W_{n+1}/W_n$ is not an elliptic function of $nz$ (it carries the factor $\sigma(z)^{-2n-1}$), so there is no elliptic analogue of
the Hurwitz-type shift relations that drive the classical constructions. Also, the naive Hankel determinants
$H_K=\det(W_{i+j+1}^{-1})_{0\le i,j<K}$ do not factor over the terms of the sequence: on $37a$, for $5\le K\le7$, the
numerator of $H_K$ has prime factors whose rank of apparition (the least $n$ with $q\mid W_n$) exceeds $400$, far
beyond the indices $1,\dots,2K-1$ that occur (\texttt{anc/check\_hankel.py}; e.g.\
$H_5=164189/151200$ with $164189=113\cdot1453$).
\end{remark}

\subsection{An intermediate case: the 3-smooth numbers}\label{subsec:smooth}
Let $A_{2,3}=\{2^a3^b:a,b\ge0\}$ and $\xi_{2,3}=\sum_{n\in A_{2,3}}W_n^{-s}$. This index set lies between the finite
unions of Theorem~\ref{thm:unions} and $\NN$.

\begin{proposition}\label{prop:smooth}
Assume \textup{(SD)}, and let $\xi_{2,3,\le X}=\sum_{n\in A_{2,3},\,n\le X}W_n^{-s}$.
\begin{enumerate}
\item The common denominator $Q_X=\lcm\{|W_n|^s:n\in A_{2,3}\cap[1,X]\}$ of the partial sums satisfies
\[
\log Q_X=sh\,m(X)+O((\log X)^{C+4}),\qquad m(X)=\sum_{n\in A_{2,3},\,n\le X}J_2(n),
\]
with $m(X)\gg X^2\log X$.
\item The reduced denominator of $\xi_{2,3,\le X}$ is divisible by $\prod_t|\Phi_t|^s$, the product over the column
tops $t\in A_{2,3}\cap(X/2,X]$, and
\[
\log\den(\xi_{2,3,\le X})\ \ge\ \Bigl(\frac{sh}6+o(1)\Bigr)X^2\log_3X .
\]
\item $n'(X)\le2X$. Hence $\log\den(\xi_{2,3,\le X})/(sh\,n'(X)^2)\ge(\frac1{24}+o(1))\log_3X\to\infty$, and the
partial-sum criterion (Lemma~\ref{lem:criterion}) does not apply to $A_{2,3}$, whatever common denominator is used.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $D=A_{2,3}\cap[1,X]$. (1) $D$ is divisor-closed, so by Lemma~\ref{lem:lcm} $Q_X^{1/s}$ is the product of the
$|\Phi_n|$ over $n\in D$, and the estimate follows as in Proposition~\ref{prop:N1}(2), there being $O((\log X)^2)$
factors, each with $\tau(n)=O((\log X)^2)$. The lower bound for $m(X)$ follows from (2), or directly as there.

(2) For each $b$ with $3^b\le X$, the column $\{2^a3^b\}_{a\ge0}$ has a largest element $t\le X$, its top, and
$t>X/2$. The tops are $\lfloor\log_3X\rfloor+1$ distinct numbers in $(X/2,X]$, so none divides another, and each top
$t$ is the only multiple of $t$ in $D$. Let $q$ be a prime dividing $\Phi_t$ for a top $t$. In the notation of the
proof of Lemma~\ref{lem:lcm}, $r_k(q)=t$ for some $k$; as the $r_k(q)$ form a divisor chain, every $r_k(q)$ either
divides $t$ or is a multiple of $t$. For $n\in D\setminus\{t\}$ no multiple of $t$ divides $n$, so
$\ord_qW_n=\#\{k:r_k(q)\mid n\}\le\#\{k:r_k(q)\mid t,\ r_k(q)\ne t\}<\ord_qW_t$. Hence the term $W_t^{-s}$ has strictly
the smallest $q$-adic valuation, and $\ord_q\xi_{2,3,\le X}=-s\ord_qW_t\le-s\ord_q\Phi_t$. Two different tops cannot
both occur among the $r_k(q)$, since neither divides the other; so the $\Phi_t$ are pairwise coprime, and
$\prod_t|\Phi_t|^s$ divides the denominator. Finally, by Möbius inversion of \eqref{eq:growth} as in the proof of
Proposition~\ref{prop:N1}(2), $\log|\Phi_t|=hJ_2(t)+O((\log X)^{C+2})$, and $J_2(t)\ge\frac23t^2>\frac16X^2$.

(3) The least power of $2$ exceeding $X$ is at most $2X$, so $n'(X)\le2X$; combine with (2).
\end{proof}

Exactly, for $37a$ with $s=1$ and $X=96,192,384,768$, the reduced denominator satisfies $\log\den/h=25296$, $101372$,
$457315$, $2302438$ against $J_2$-masses $25320$, $101280$, $457608$, $2302824$; the ratio of cost to gain
$\log\den/(h\,n'(X)^2)$ is $2.169$, $2.173$, $2.450$, $3.084$. Here $h=\hh(P)=0.0255557041\ldots$ (PARI; $\hW=\hh(P)$ on
$37a$ by Remark~\ref{rem:hW}), the logarithms are Arb balls of exact integers, and the script also confirms the
divisibility of Proposition~\ref{prop:smooth}(2) in these four cases (\texttt{anc/smooth23.py}). So, numerically,
the reduced denominators are as large as the common denominator $Q_X$, not only as large as the lower bound (2).

Fixed-dimension methods do not reach $A_{2,3}$ either. Liouville's inequality handles at most four $3$-chains
(Theorem~\ref{thm:unions}, Remark~\ref{rem:unionlimits}), and the Subspace count of Remark~\ref{rem:subspace} at most
ten. The cost grows linearly in the number of columns, the gain per column is bounded, and $A_{2,3}\cap[1,X]$ needs
$\asymp\log X$ columns, because any finite union of chains has $O(\log X)$ elements up to $X$ while $A_{2,3}$ has
$\asymp(\log X)^2$. So the problem for $A_{2,3}$ is infinite-dimensional in the same way as the full sum, with a
logarithmic instead of a linear deficit.

\emph{A Mahler-type system.} Using $\psi_{mn}(Q)=\psi_n(mQ)\,\psi_m(Q)^{n^2}$ one checks that
$G(Q,\gamma)=\sum_{n\in A_{2,3}}\gamma^{n^2}/\psi_n(Q)$ satisfies
\[
G(Q,\gamma)=\gamma+G(\varphi_2(Q,\gamma))+G(\varphi_3(Q,\gamma))-G(\varphi_6(Q,\gamma)),
\]
where $\varphi_m(Q,\gamma)=\bigl(mQ,\ \gamma^{m^2}/\psi_m(Q)\bigr)$,
and $\xi_{2,3}=G(P,1)$ for $s=1$. The maps $\varphi_m$ are lifts of $[m]$ to the total space of a line bundle on $E$.
Two features put this beyond current Mahler theory: there are two multiplicatively independent maps, and the orbit
does not converge. Identifying $E(\RR)^0$ with $\RR/\ZZ$, the point $2P$ corresponds to an irrational number, so by
Furstenberg's theorem \cite{Fur67} the points $2^a3^bP$ ($a\ge1$, $b\ge0$) are dense in $E(\RR)^0$; the iteration
therefore comes arbitrarily close to the real $2$- and $3$-torsion points, where $\psi_2$ and $\psi_3$ vanish, i.e.\ it
meets small divisors.

\emph{The classical prototype.} The function $f(x)=\sum_{n\in A_{2,3}}x^n$ satisfies $f(x)=x+f(x^2)+f(x^3)-f(x^6)$,
equivalently $f(x)-f(x^2)=\sum_{b\ge0}x^{3^b}$: a $2$-Mahler equation whose inhomogeneous term is a $3$-Mahler function.
At $x=1/2$ the value $f(1/2)$ is transcendental by Bailey, Borwein, Crandall and Pomerance \cite{BBCP04}, because its
binary expansion has only $O((\log N)^2)$ nonzero digits among the first $N$, while it is irrational simply because a
binary expansion with infinitely many $1$'s of density zero is not eventually periodic. The same holds at $x=1/b$ for
every integer $b\ge2$: the base-$b$ digits of $f(1/b)$ are $1$ at the $3$-smooth positions and $0$ elsewhere, so
$f(1/b)$ is irrational for the same reason, and the base-$b$ analogue of the BBCP bound (a real algebraic number of
degree $d\ge2$ has more than $C N^{1/d}$ nonzero base-$b$ digits among the first $N$ for all $N$ beyond an explicit
bound, $C>0$ explicit) is due to Adamczewski and Faverjon \cite[Th\'eor\`eme~1]{AF12}.
For a general algebraic $x$, e.g.\ $x=2/3$, we found no result, and the partial sums fail for the same reason as above.
The multi-base theory of Mahler functions (Adamczewski--Faverjon \cite{AF17,AF26} and the work they cite) is where one
would look. We regard the irrationality of $f(2/3)$ as a natural first test for any method aimed at $\xi_{2,3}$.
The function $f$ is not $k$-Mahler for any $k\ge2$: otherwise $f(x)-f(x^2)$ or $f(x)-f(x^3)$ would be Mahler in two
multiplicatively independent bases and hence rational \cite{AB17}, which it is not. What the multi-base theory does give
is the following. For algebraic $0<|\alpha|<1$ and distinct $m_1,m_2\in A_{2,3}$, telescoping writes
$f(\alpha^{m_1})-f(\alpha^{m_2})$ as $H(\beta)+G(\beta)$ at a power $\beta$ of $\alpha$, where $H$ is a nonrational
$3$-Mahler function and $G$ a nonrational $2$-Mahler function, each satisfying an inhomogeneous equation of order one.
Both values are transcendental by Mahler's theorem, and they are algebraically independent by
\cite[Theorem~1.1]{AF26}. Hence \emph{at most one of the numbers $f(\alpha^m)$, $m\in A_{2,3}$, is algebraic}
[proof sketch]. The irrationality of $f(2/3)$ thus amounts to excluding a single exceptional value, and no known method
does so.

\section{Questions}\label{sec:questions}

\begin{question}[one smooth example]\label{q:one}
Prove that $\zeta_W(s)\notin\QQ$ for a single pair $(E,P)$ with $E$ smooth and a single $s\ge1$, for instance
$\sum_n1/\psi_n(0,0)$ on $37a$. By Section~\ref{sec:obstructions}, this needs rational approximations that are not
truncations of the series and whose archimedean gain is cubic in their length.
\end{question}

\begin{question}[the 3-smooth sum]\label{q:smooth}
Is $\xi_{2,3}=\sum_{a,b\ge0}W_{2^a3^b}^{-1}$ irrational? As a first step, is $\sum_{n\ 3\text{-smooth}}(2/3)^n$
irrational? (Section~\ref{subsec:smooth}.) More generally, for which index sets $A$ of zero density can one prove
$\xi_A\notin\QQ$? Theorem~\ref{thm:tower} gives sets with $\gg X/f(X)$ elements up to $X$ infinitely often, but all of
them come from gaps; a set such as the squarefree numbers, or $\NN$ itself, has no such gaps.
\end{question}

\begin{question}[several chains]\label{q:subspace}
Complete the exceptional-subspace analysis of Remark~\ref{rem:subspace}: are $1$ and the sums over the ten columns
$\{2^j3^a\}_{a\ge0}$, $0\le j\le9$, linearly independent over $\overline\QQ$? Are the chain sums at several
independent points of $E(\QQ)$ linearly independent?
\end{question}

\begin{question}[even $s$ and CM]\label{q:even}
In the nodal stratum $\zeta_W(2s)$ is a quasi-modular form evaluated at an algebraic value of $q$, and Nesterenko's theorem
gives transcendence. Is there an analogous structure for $\zeta_W(2s)$ on smooth curves, perhaps for curves with complex
multiplication? We have no candidate formula, and our PSLQ searches (Section~\ref{sec:numerics}) found no relation of
$\zeta_W(1)$ with periods and quasi-periods, including for the CM curves $y^2=x^3-25x$ and $y^2=x^3-2x$.
\end{question}

\begin{question}[function fields and $p$-adic analogues]\label{q:ff}
Theorem~\ref{thm:pencil} is a characteristic-$0$ function-field statement. Over $\FF_p(t)$ algebraicity of a power
series is decided by automaticity (Christol's theorem \cite{CKMR80}). For a supersingular curve the
multiplication-by-$p$ map is purely inseparable, so one may expect relations between $W_{pn}$ and $W_n^{p^2}$ (a
Frobenius-digit structure), which would suggest attacking $\sum_nW_n(t)^{-1}$ through Christol's theorem. Is it
transcendental over $\FF_p(t)$? Is there a $p$-adic analogue of Conjecture~\ref{conj:E}, for instance through the
formal group at a supersingular prime?
\end{question}

\begin{question}[degenerations]\label{q:tate}
For a family of curves degenerating to a split node one can expand $\zeta_W(s)$ in the Tate parameter $q$,
$\zeta_W(s)=A_0+A_1q+\cdots$, with $A_0$ the nodal value. Can the Hankel-determinant method of
\cite{KriL,KriB} be extended to prove that $1,A_0,A_1$ are linearly independent, as a first-order result off the nodal
stratum?
\end{question}

\begin{question}[independence]\label{q:indep}
Are $1,\zeta_W(1),\zeta_W(2),\dots$ linearly independent over $\QQ$? Even the irrationality of
$\zeta_W(1)\pm\zeta_W(2)$ seems out of reach.
\end{question}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}